\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{linkcol}{rgb}{0.05,0.22,0.45}
\usepackage[colorlinks=true,linkcolor=linkcol,citecolor=linkcol,urlcolor=linkcol,
  pdftitle={Evasiveness of degree thresholds},
  pdfauthor={Stephanie S. Buss and Sam Buss}]{hyperref}

\newcommand{\LeanSource}{are available online at \url{https://github.com/sambuss/ARP_Evasiveness_DegreeThresholds}}

\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\rightarrow}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\bd}{\partial}
\newcommand{\lean}[1]{\texttt{#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}

\title{Evasiveness of degree thresholds}
\author{Stephanie S. Buss\\[2pt]
  {\small Department of Neurology}\\
  {\small Beth Israel Deaconess Medical Center}\\
  {\small and Harvard Medical School}\\
  {\small Boston, MA, USA}\\
  {\small \texttt{sbuss@bidmc.harvard.edu}}
 \and
  Sam Buss\\[2pt]
  {\small Department of Mathematics}\\
  {\small University of California, San Diego}\\
  {\small La Jolla, CA, USA}\\
  {\small \texttt{sbuss@ucsd.edu}}}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
For $1\le k\le n$ and $1\le d<n$, let $P_{n,k,d}$ be the property of graphs on
$n$ vertices of having at least $k$ vertices of degree at least~$d$. We prove
that $P_{n,k,d}$ is evasive for all $n$, $k$ and $d$: every deterministic
decision tree that decides it by adjacency queries must query all $\binom n2$
pairs of vertices on some input. The proof computes the signed number of
graphs that fail the property and are invariant under an $n$-cycle, or under
two disjoint $n/2$-cycles, and shows that one of the two numbers is nonzero.
The same numbers show that the simplicial complex of the graphs that fail the
property, a partially bounded degree complex, is not $\Q$-acyclic, and they
bound from below the number of inputs on which all pairs must be queried.
Many cases were known: $n$ a prime power and $n=6$ (Kahn, Saks and
Sturtevant); $n=10$ (from restrictions found by Engstr\"om); the conditions on
the maximum and minimum degree and some cases with small $k$ and $d$ (announced
or proved by Triesch); and, for all sufficiently large $n$, the cases with
$k+d\le n^{1/4-\varepsilon}$, for fixed $\varepsilon>0$, and their duals
(Babai, Banerjee, Kulkarni and Naik; Shparlinski). We know of no earlier proof
that covers all $n$, $k$ and~$d$.
The proof of evasiveness has been formalized and checked in Lean~4. The
theorem, its proof and the formalization were produced by ChatGPT; they were
checked, compared with the literature, written up and revised by Claude (see
the AI statement).
\end{abstract}

{\small\noindent
\par}

\section{Introduction}\label{sec:intro}

Fix $n\ge2$ and let $E=\binom{[n]}{2}$ be the set of pairs of vertices. A graph
on the vertex set $[n]=\{1,\dots,n\}$ is identified with its set of edges
$G\subseteq E$. A \emph{graph property} is a family $P\subseteq 2^E$ that is
invariant under the permutations of $[n]$; it is \emph{monotone} if it is
closed under adding edges, and \emph{nontrivial} if $\emptyset\ne P\ne 2^E$. A
(deterministic) \emph{decision tree} for $P$ decides whether an unknown graph
$G$ belongs to $P$ by a sequence of queries ``is $e\in G$?'', where the pair
$e$ queried next may depend on the answers so far. We assume throughout that a
decision tree never queries the same pair twice on one branch. Nothing is lost:
a repeated query can be removed, together with the subtree for the answer that
contradicts the earlier one, and this changes neither the output nor, on any
input, the set of pairs that are queried. With this convention every branch is
followed by some input, and the \emph{depth} of the tree, the largest number
of queries made on an input, is the length of its longest branch. Querying all
pairs decides any property, so there is always a decision tree of depth
$\binom n2$. The property $P$ is \emph{evasive} if no decision tree for $P$ has
smaller depth; equivalently, if every decision tree for $P$ queries all
$\binom n2$ pairs on at least one input. The Aanderaa--Karp--Rosenberg
conjecture, or evasiveness conjecture, asserts that every nontrivial monotone
graph property is evasive. Kahn, Saks and Sturtevant~\cite{KSS} proved it when
$n$ is a prime power and when $n=6$. To our knowledge it is open for every
other~$n$, the smallest being $n=10$~\cite{AB,WP}. For background
see~\cite{Miller,BMZ}.

This paper treats conditions on the degrees. For $1\le k\le n$ and
$1\le d\le n-1$ let
\[
  P_{n,k,d}=\bigl\{G\subseteq E:\ \text{at least $k$ vertices of $G$ have degree
  at least $d$}\bigr\},
\]
the property that the $k$-th largest degree is at least~$d$. Each $P_{n,k,d}$
is a nontrivial monotone graph property; $P_{n,1,d}$ and $P_{n,n,d}$ say that
the maximum degree, respectively the minimum degree, is at least~$d$.

\begin{theorem}\label{thm:main}
For all integers $n\ge2$, $1\le k\le n$ and $1\le d\le n-1$, the property
$P_{n,k,d}$ is evasive.
\end{theorem}

The case that prompted this work is $(k,d)=(5,4)$, a necessary condition for
containing~$K_5$ (see Example~\ref{ex:ten} and Remarks~\ref{rem:euler}
to~\ref{rem:strategy}). It is far from sufficient: $K_{4,4}$ satisfies it and
contains no triangle. That containing a complete graph of given order is
evasive is a theorem of Bollob\'as~\cite{Bol76}.

The proof uses the topological method of~\cite{KSS} in its simplest form, with
cyclic groups only. Let
\[
  \Delta_{n,k,d}=2^E\setminus P_{n,k,d}
\]
be the family of graphs with fewer than $k$ vertices of degree at least~$d$. It
is closed under deleting edges, that is, it is an abstract simplicial complex
with ground set~$E$. A permutation $\sigma$ of $[n]$ acts on $E$ and on graphs,
and the graphs $G$ with $\sigma G=G$ are the unions of orbits of $\sigma$
on~$E$. Write $o_\sigma(G)$ for the number of orbits contained in such a $G$,
and put
\begin{equation}\label{eq:S}
  S_{n,k,d}(\sigma)=\sum_{\substack{G\in\Delta_{n,k,d}\\ \sigma G=G}}
  (-1)^{o_\sigma(G)} .
\end{equation}
If $P_{n,k,d}$ is not evasive then $S_{n,k,d}(\sigma)=0$ for every $\sigma$
(Proposition~\ref{prop:test}). Theorem~\ref{thm:main} therefore follows from
the next result.

\begin{theorem}\label{thm:sums}
Let $n\ge2$, $1\le k\le n$ and $1\le d\le n-1$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $\sigma$ is an $n$-cycle, then
 $S_{n,k,d}(\sigma)=(-1)^j\binom{\lfloor n/2\rfloor-1}{j}$ with
 $j=\lfloor (d-1)/2\rfloor$ when $n$ or $d$ is odd, and $S_{n,k,d}(\sigma)=0$
 when $n$ and $d$ are both even.
\item If $n=2m$ and $d$ are both even and $\sigma$ is a product of two disjoint
 $m$-cycles, then $S_{n,k,d}(\sigma)\ne0$.
\end{enumerate}
\end{theorem}

The binomial coefficient in (a) is positive because
$0\le j\le\lfloor n/2\rfloor-1$. The value in (b) is given in
Proposition~\ref{prop:two}, and its sign in Proposition~\ref{prop:neg}.
The numbers $S_{n,k,d}(\sigma)$ give more than Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:acyclic}
For every permutation $\sigma$ of $[n]$, the reduced rational homology of the
complex $\Delta_{n,k,d}$ has total dimension at least $|S_{n,k,d}(\sigma)|$. In
particular $\Delta_{n,k,d}$ is not $\Q$-acyclic, and so it is neither
contractible nor collapsible.
\end{corollary}

Here homology is that of the augmented chain complex, with the empty face in
degree~$-1$. With this convention the complex $\{\emptyset\}$, which occurs for
$d=1$ and $k\le2$, has reduced homology $\Q$ in degree~$-1$.

\begin{corollary}\label{cor:count}
Let $\cT$ be a decision tree for $P_{n,k,d}$ and let $\sigma$ be a permutation
of~$[n]$. Then $\cT$ queries all $\binom n2$ pairs on at least
$|S_{n,k,d}(\sigma)|$ graphs in $P_{n,k,d}$ and on at least
$|S_{n,k,d}(\sigma)|$ graphs not in $P_{n,k,d}$.
\end{corollary}

For $(n,k,d)=(10,5,4)$, for example, the identity permutation gives at least
$620{,}815{,}104$ graphs of each kind (Remark~\ref{rem:euler}).

\subsection*{The method, and why it stops here}

Nothing in the technique is new. Proposition~\ref{prop:test} is the fixed
point argument of~\cite{KSS} for a cyclic group. Evaluating a signed count of
invariant graphs for a well-chosen group that is not transitive on the
vertices is also the strategy of Chakrabarti, Khot and Shi~\cite{CKS} and of
Babai, Banerjee, Kulkarni and Naik~\cite{BBKN}. In those papers the difficulty
is to find groups whose invariant graphs can be controlled for the property at
hand, and this is where the arithmetic of $n$ enters. Here two facts make the
count easy for every~$n$. The property depends only on the degree sequence.
And a graph that is invariant under an $n$-cycle is regular, while a graph that
is invariant under two disjoint $n/2$-cycles has one degree on each of the two
cycles. Membership in the property can therefore be read off from one or two
numbers, and the signed count collapses to a sum of binomial coefficients.

This is why the proof is short, and it is also why it does not go further. For
a property such as containing a given subgraph, the invariant graphs in the
property are in general not described by their degrees, and nothing forces
either of the two signed counts to be nonzero. Containing a triangle, on six
vertices, is an example. Under a $6$-cycle the orbits on the pairs are a
hexagon, a pair of disjoint triangles and a perfect matching, and the first
two are both $2$-regular. The invariant graphs without a triangle are the four
unions of the hexagon and the matching, with signed count $(1-1)^2=0$. Under
two disjoint $3$-cycles they are the eight unions of the three matchings
between the two cycles, with signed count $(1-1)^3=0$. So both counts vanish,
although the property is evasive~\cite{Bol76,KSS}. (For this property other
permutations do give a nonzero count; the identity gives~$3$.)

The argument of~\cite{KSS} for prime powers avoids any count by using the
affine group of a field with $n$ elements, which is doubly transitive on the
vertices, so that the only invariant graphs are the empty and the complete
graph. The fixed point theorem of Oliver~\cite{Oliver} on which it rests
requires a group $\Gamma$ with subgroups $\Gamma_1\lhd\Gamma_2\lhd\Gamma$ such
that $\Gamma_1$ is a $p$-group, $\Gamma_2/\Gamma_1$ is cyclic and
$\Gamma/\Gamma_2$ is a $q$-group, for primes $p$ and~$q$
(see~\cite[Section~2.3]{BBKN}). Such a group is solvable, and a solvable group
of permutations of the vertices that is transitive on the pairs exists only
when $n$ is a prime power. Indeed, for $n\ge3$ a minimal normal subgroup $N$ of
such a group is a $p$-group for some prime~$p$. The pairs that lie inside an
orbit of $N$ form an invariant set of pairs, which is not empty; so $N$ is
transitive on the vertices and $n$ is a power of~$p$. That argument is
therefore not available for $n=10$, and the present method says nothing about
the general conjecture there. Proposition~\ref{prop:degseq} records how far
the count for one cycle reaches.

\subsection*{Earlier work}

\emph{Orders.} By~\cite{KSS}, Theorem~\ref{thm:main} was known when $n$ is a
prime power and when $n=6$. For $n=10$ it follows from a theorem in a preprint
of Engstr\"om~\cite[Theorem~14]{Eng}. He determines six possible patterns for
the set of vertex-transitive graphs in $2^E\setminus P$ when $P$ is a
nontrivial monotone property on $10$ vertices that is not evasive. In each
pattern exactly one of two $4$-regular graphs belongs to $2^E\setminus P$:
$K_{5,5}$ minus a perfect matching, and $2K_5$ (the circulant graphs on
$\Z_{10}$ with distances $\{1,3\}$ and $\{2,4\}$, called $G_{1,3}$ and
$G_{2,4}$ there). But $\Delta_{10,k,d}$ contains both or neither. So,
granting~\cite{Eng}, Theorem~\ref{thm:main} is not new for $n\le11$. In a
preprint of December 2026, Wu and Peng~\cite{WP} sharpen the restrictions at
$n=10$ and show, for $n=ps$
with $s$ a prime power and $p\in\{2,3\}$ (and for certain other primes~$p$),
that $2^E\setminus P$ contains exactly one of the graphs $pK_s$ and its
complement when $P$ is not evasive~\cite[Theorem~3]{WP}. Since $pK_s$ is
$(s-1)$-regular and its complement is $(p-1)s$-regular, this would give
Theorem~\ref{thm:main} for those $n$ whenever $d<s$ or $d>(p-1)s$. We have not
checked the proofs in~\cite{Eng} and~\cite{WP}.

\emph{Small parameters.} Several pairs $(k,d)$ were known for every~$n$.
Evasiveness is preserved by duality (Section~\ref{sec:test}), and the dual of
$P_{n,k,d}$ is $P_{n,\,n+1-k,\,n-d}$ by~\eqref{eq:dual}; so each case below
comes with its dual.
\begin{itemize}[nosep,leftmargin=1.6em]
\item Best, van Emde Boas and Lenstra~\cite[Examples 11, 13, 14]{BvEBL} treated
 $d=1$, for all~$k$, and $(k,d)=(1,2)$, $(1,n-1)$. The duals are $d=n-1$, for
 all~$k$, and $(k,d)=(n,n-2)$.
\item In an abstract of 1984, Triesch~\cite{TriSLC} announced that the methods
 of~\cite{KSS} give the evasiveness of every nontrivial property closed under
 deleting edges all of whose graphs are planar, or all of whose graphs have girth
 greater than~$5$, and of the conditions ``maximum degree at most~$c$'',
 ``maximum degree at least~$c$'', and the same two for the minimum degree, with
 no restriction on $n$ stated. The degree conditions are the cases $k=1$ and
 $k=n$ of Theorem~\ref{thm:main}. The first statement covers
 $\Delta_{n,k,d}$ for $k\le5$ and $d\le3$: a graph with at most four vertices
 of degree at least $3$ contains no subdivision of $K_5$ or $K_{3,3}$, so it is
 planar. The abstract contains no proofs.
\item By their abstracts, Triesch's later papers prove evasiveness for the
 nontrivial properties closed under deleting edges that contain no graph of
 girth less than~$5$~\cite{Tri94}, and for those that consist of bipartite
 graphs only~\cite{Tri96}. Either result covers $\Delta_{n,k,d}$ for $k\le3$ and
 $d\le2$, whose members are forests.
\end{itemize}

\emph{Large $n$.} The graphs in $\Delta_{n,k,d}$ have at most
$\tfrac12\bigl((k-1)(n-1)+(d-1)(n-k+1)\bigr)<\tfrac12(k+d)n$ edges. Babai,
Banerjee, Kulkarni and Naik~\cite[Theorem~1.4(c)]{BBKN} proved that the
nontrivial properties closed under deleting edges whose graphs have at most
$c\,n\log n$ edges, for a certain constant $c>0$, are evasive for all
sufficiently large~$n$, and Shparlinski~\cite[Theorem~1]{Shp} raised the bound
on the number of edges to $n^{5/4+o(1)}$. Hence Theorem~\ref{thm:main} was
known for all sufficiently large $n$ when $k+d\le n^{1/4-\varepsilon}$, for any
fixed $\varepsilon>0$, and by duality when
$(n+1-k)+(n-d)\le n^{1/4-\varepsilon}$; in particular it was known for fixed
$k$ and~$d$. By~\cite[Theorem~1.4(d)]{BBKN} the same conclusion holds for the
nontrivial properties closed under deleting edges whose graphs have no cycle of
length greater than $(1-\varepsilon)n/4$. This covers $d\le2$ and
$k\le(1-\varepsilon)n/4$, since a graph in $\Delta_{n,k,2}$ has no cycle of
length $k$ or more. For fixed $k$ and $d$ there are also results on subgraph
containment: $P_{n,1,d}$ is the property of containing the star $K_{1,d}$, and
containing a fixed bipartite graph is evasive for all sufficiently
large~$n$~\cite[Theorem~5.3]{CKS}. In general the
minimal graphs in $P_{n,k,d}$ have at most $kd$ edges
(Remark~\ref{rem:cert}), so $P_{n,k,d}$ is the property of containing one of
finitely many graphs, for which evasiveness for large $n$ is also stated in
the preprint~\cite{Shi}. These results give nothing for a particular~$n$, nor
for $k$ and $d$ in the middle range.

To summarize: every pair $(k,d)$ was covered for $n\le11$ (for $n=10$
granting~\cite{Eng}), and some pairs for every~$n$; we know of no earlier
proof for all $n$, $k$ and $d$, or, for instance, for $(n,k,d)=(12,5,4)$.

\emph{The complexes.} $\Delta_{n,1,d}$ is the complex of graphs of maximum
degree at most $d-1$, a bounded degree complex (the matching complex for
$d=2$). In general $\Delta_{n,k,d}$ consists of the graphs in which some
$n-k+1$ vertices have degree at most $d-1$; in the terminology of
Jonsson~\cite[Section~12.2]{JonT} it is the partially bounded degree complex
$\mathsf{PBD}_n^{\lambda;\,n-k+1}$ with $\lambda=(d-1,\dots,d-1)$. For the
analogous complexes of graphs with loops,
Dong~\cite{Dong,DongJA} characterized collapsibility, which there is
equivalent to $\Q$-acyclicity, and reduced the partially bounded case to the
bounded one~\cite[Theorems 12.14 and 12.21]{JonT}. For simple graphs less is
known. For instance, \cite[Section~12.3]{JonT} gives the Euler characteristic
of the complex of graphs of maximum degree at most $c$ only for $c\le2$ and
$c\ge n-3$, and Singh~\cite[Theorem~1.1]{Singh} showed that $\Delta_{n,1,n-1}$
is homotopy equivalent to a wedge of $n-1$ spheres for $n\ge3$.
See~\cite{Wachs} for a survey. Corollary~\ref{cor:acyclic} shows that none of
the complexes $\Delta_{n,k,d}$ of simple graphs is $\Q$-acyclic.

\emph{Recent work.} Three recent preprints on Hexagon state evasiveness
results for other explicit families: containing a cycle of prescribed length,
for all $n$~\cite{Ganz1}; nontrivial properties preserved by homomorphisms,
for all $n$~\cite{Ganz2}; and containing a graph of a fixed finite family, for
large $n$~\cite{Shi}. We have not checked them. Degree thresholds are in
general not of the first two kinds. Questions
about degrees that are not monotone, such as the existence of a vertex of
given degree, are studied in~\cite{GJR}.

\emph{Literature not consulted.} We have not consulted Chapter~VIII of
Bollob\'as's book~\cite{BolB}, the classical account of evasiveness in graph
theory; Triesch's dissertation~\cite{TriDiss}, where the proofs of the results
announced in~\cite{TriSLC} are most likely to be found; the full text
of~\cite{Tri94,Tri96}, of which we have seen only the abstracts; the paper of
Milner and Welsh~\cite{MW}; or Dong's work~\cite{Dong,DongJA}, which we cite
through~\cite{JonT}. Jonsson's work was read in its thesis
version~\cite{JonT}, and the numbers of theorems and sections are those of the
thesis, not of the monograph~\cite{JonB}. We therefore do not know how Triesch
proved the cases $k\in\{1,n\}$, nor whether his arguments extend to $1<k<n$.
We found no statement of Theorem~\ref{thm:main} for all $k$ in the sources that
we did consult.

\section{The cyclic test}\label{sec:test}

In this section $E$ is any finite set, the ground set, and
$\Delta\subseteq 2^E$ is closed under taking subsets. Not every element of $E$
need belong to a member of~$\Delta$. A decision tree for $\Delta$ queries
elements of $E$ and decides whether the input $F\subseteq E$ belongs
to~$\Delta$; as in Section~\ref{sec:intro}, it never repeats a query on a
branch. Let $\sigma$ be a permutation of $E$ with $\sigma(\Delta)=\Delta$. The
sets $F$ with $\sigma F=F$ are the unions of orbits of~$\sigma$; with
$o_\sigma(F)$ the number of orbits contained in $F$, put
\[
  S_\Delta(\sigma)=\sum_{\substack{F\in\Delta\\ \sigma F=F}}(-1)^{o_\sigma(F)} .
\]
For $E=\binom{[n]}2$ and $\Delta=\Delta_{n,k,d}$ this is~\eqref{eq:S}.

\begin{proposition}[Cyclic test]\label{prop:test}
If some decision tree for $\Delta$ has depth less than $|E|$, then
$S_\Delta(\sigma)=0$ for every permutation $\sigma$ of $E$ that
preserves~$\Delta$.
\end{proposition}

In topological terms, if $\Delta\ne\emptyset$, a decision tree of depth less
than $|E|$ makes $\Delta$ collapsible, hence $\Q$-acyclic~\cite{KSS}. The fixed
point set of $\sigma$ on the geometric realization of $\Delta$ has a simplex of
dimension $o_\sigma(F)-1$ for each nonempty $\sigma$-invariant $F\in\Delta$,
spanned by the barycentres of the orbits contained in~$F$. So
$-S_\Delta(\sigma)$ is its reduced Euler characteristic, which vanishes by the
Lefschetz trace formula. This is the case of a cyclic group in the fixed point
theorem of Oliver~\cite{Oliver} on which~\cite{KSS} rests. We give a direct
proof in three steps.

\begin{proof}
\emph{Step 1: a pairing.} Let $\cT$ be a decision tree for $\Delta$ of depth
less than~$|E|$. Draw $\cT$ with the branch for the answer ``absent'' on the
left at every query, and order the leaves from left to right. On the branch to
a leaf $\lambda$ fewer than $|E|$ elements are queried; choose an element
$u_\lambda\in E$ that is not. If $F$ reaches $\lambda$ then so does the set
obtained from $F$ by adding or removing $u_\lambda$, and the two sets receive
the same answer. Hence $\Delta$ is partitioned into pairs
$\{F,\,F\cup\{u_\lambda\}\}$ with $u_\lambda\notin F$, where $\lambda$ is the
leaf reached by both. We call $F$ the lower and $F\cup\{u_\lambda\}$ the upper
member of the pair, and say that the pair lies at~$\lambda$. Let $N$ be the
number of pairs, so $|\Delta|=2N$.

\emph{Step 2: exactness.} Fix a linear order on $E$ and let $V$ be the rational
vector space with basis the symbols $[F]$, $F\in\Delta$. For distinct elements
$e_1,\dots,e_j$ with $F=\{e_1,\dots,e_j\}\in\Delta$ write
$[e_1,\dots,e_j]=\pm[F]$, with the sign of the permutation that sorts
$e_1,\dots,e_j$. Define $\bd\colon V\to V$ by $\bd[\emptyset]=0$ and
\[
  \bd[e_1,\dots,e_j]=\sum_{i=1}^{j}(-1)^{i-1}
  [e_1,\dots,\widehat{e_i},\dots,e_j] .
\]
When the elements are listed in another order, both sides change by the sign
of the reordering, so $\bd$ is a well-defined linear map. Then $\bd\bd=0$. Let
$M$ be the $N\times N$ matrix whose entry at an upper member $U$ and a lower
member $F$ is the coefficient of $[F]$ in $\bd[U]$. If $U$ and $F$ form a pair,
this entry is~$\pm1$. Suppose that it is nonzero for some $U$ lying at
$\lambda$ and some $F$ from another pair. Then $F=U\setminus\{e\}$ with
$e\ne u_\lambda$, so $u_\lambda\in F$. Every input that reaches $\lambda$ and
contains $u_\lambda$ is an upper member, so $F$ does not reach~$\lambda$. As
$U$ and $F$ differ only in~$e$, their branches in $\cT$ separate at a query
of~$e$, where $F$ goes left and $U$ goes right; hence the leaf of $F$ is to the
left of~$\lambda$. Listing the pairs in the order of their leaves, with pairs
at the same leaf in any order, therefore makes $M$ triangular with diagonal
entries~$\pm1$, and $\rank\bd\ge N$. Hence
$\dim\ker\bd=2N-\rank\bd\le N\le\dim\im\bd$, and as $\im\bd\subseteq\ker\bd$ it
follows that $\im\bd=\ker\bd$.

\emph{Step 3: a trace.} Define $\tau\colon V\to V$ by
$\tau[e_1,\dots,e_j]=(-1)^j[\sigma e_1,\dots,\sigma e_j]$. Then
$\tau\bd=-\bd\tau$. Put $Z=\ker\bd=\im\bd$. Then $\tau Z\subseteq Z$, and the
isomorphism $V/Z\to Z$ induced by $\bd$ carries the action of $\tau$ on $V/Z$
to the action of $-\tau$ on~$Z$. Therefore
\[
  \tr\tau=\tr(\tau|_Z)+\tr(\tau|_{V/Z})=\tr(\tau|_Z)-\tr(\tau|_Z)=0 .
\]
On the other hand $[F]$ occurs in $\tau[F]$ only if $\sigma F=F$, and then with
coefficient $(-1)^{|F|}$ times the sign of $\sigma$ as a permutation of~$F$.
An orbit of length $\ell$ contributes $(-1)^\ell$ to the first factor and
$(-1)^{\ell-1}$ to the second, so the coefficient is $(-1)^{o_\sigma(F)}$ and
$\tr\tau=S_\Delta(\sigma)$.
\end{proof}

$(V,\bd)$ is the augmented simplicial chain complex of $\Delta$ over~$\Q$, with
$[\emptyset]$ in degree~$-1$, and $\ker\bd/\im\bd$ is the reduced rational
homology of~$\Delta$, summed over all degrees. The proof gives more than the
proposition.

\begin{proposition}[Quantitative form]\label{prop:quant}
Let $\cT$ be a decision tree for $\Delta$, and let $u$ be the number of sets
$F\in\Delta$ on which $\cT$ queries every element of~$E$. Then, for every
permutation $\sigma$ of $E$ that preserves~$\Delta$,
\[
  |S_\Delta(\sigma)|\ \le\ \dim_\Q\bigl(\ker\bd/\im\bd\bigr)\ \le\ u .
\]
In particular, if $S_\Delta(\sigma)\ne0$ for some such $\sigma$, then $\Delta$
is not $\Q$-acyclic.
\end{proposition}

\begin{proof}
In Step~1 pair only the sets in $\Delta$ that reach a leaf at which fewer than
$|E|$ elements have been queried. Each of the other sets in $\Delta$ is the
only input that reaches its leaf, and there are $u$ of them; so
$|\Delta|=2N+u$. Step~2 applies to the $N$ pairs without change and gives
$\rank\bd\ge N$. Put $Z=\ker\bd$, $B=\im\bd\subseteq Z$ and $H=Z/B$. Then
$\dim H=(2N+u-\rank\bd)-\rank\bd\le u$. In Step~3, $\tau$ preserves $Z$ and
$B$, and $\bd$ induces an isomorphism $V/Z\to B$ that carries $\tau$ to
$-\tau$. Therefore
\[
  S_\Delta(\sigma)=\tr\tau=\tr(\tau|_B)+\tr(\tau|_H)+\tr(\tau|_{V/Z})
  =\tr(\tau|_H) .
\]
Since $\sigma$ has finite order, so has $\tau$. Its eigenvalues on
$H\otimes\mathbb{C}$ are roots of unity, and $|\tr(\tau|_H)|\le\dim H$.
\end{proof}

The second inequality is the bound of Forman~\cite{Forman} and
Jonsson~\cite{JonEJC} on the number of inputs that a decision tree cannot
decide early, here obtained from the triangular matrix of Step~2. For
$\sigma=\id$ the resulting bound $|S_\Delta(\id)|\le u$ is elementary: at a
leaf with an unqueried element the sets of even and of odd size cancel.

The signed sums of a property and of its dual agree up to sign. Let
$P\subseteq2^E$ be closed under taking supersets and let
$P^*=\{F\subseteq E: E\setminus F\notin P\}$ be its dual. Write
$\Delta=2^E\setminus P$ and $\Delta^*=2^E\setminus P^*$. Exchanging the two
branches at every query of a decision tree for $\Delta$, and the two outputs,
gives a decision tree for $\Delta^*$ that follows on $E\setminus F$ the mirror
image of the branch of~$F$. So the least depth of a decision tree is the same
for $\Delta$ and for $\Delta^*$, and the new tree queries every element on
$E\setminus F$ if and only if the old one does on~$F$.

\begin{lemma}[Duality]\label{lem:dual}
Let $E\ne\emptyset$ and let $\sigma$ be a permutation of $E$ preserving~$P$.
Then $S_{\Delta^*}(\sigma)=(-1)^{o+1}S_\Delta(\sigma)$, where $o$ is the number
of orbits of $\sigma$ on~$E$.
\end{lemma}

\begin{proof}
A set $F$ lies in $\Delta^*$ if and only if $E\setminus F\in P$, and
$o_\sigma(F)=o-o_\sigma(E\setminus F)$ when $\sigma F=F$. The sum of
$(-1)^{o_\sigma(H)}$ over all $2^o$ invariant sets $H$ is $(1-1)^o=0$. Hence
\[
  S_{\Delta^*}(\sigma)=(-1)^o\sum_{\substack{H\in P\\ \sigma H=H}}
  (-1)^{o_\sigma(H)}=(-1)^o\bigl(0-S_\Delta(\sigma)\bigr). \qedhere
\]
\end{proof}

For degree thresholds the dual is again a degree threshold. A vertex of degree
$c$ in $G$ has degree $n-1-c$ in the complement of~$G$, so $G$ has at least $k$
vertices of degree at least $d$ if and only if its complement has fewer than
$n+1-k$ vertices of degree at least $n-d$. Thus
\begin{equation}\label{eq:dual}
  P_{n,k,d}^{\,*}=P_{n,\,n+1-k,\,n-d} .
\end{equation}

\section{One cycle}\label{sec:one}

From here on, $\binom ab=0$ unless $0\le b\le a$. Let $q\ge2$ and let $\rho$ be
the rotation $a\mapsto a+1$ of $\Z_q$, acting on the pairs of elements
of~$\Z_q$. Its orbits are the classes
\[
  C_h=\bigl\{\{a,a+h\}: a\in\Z_q\bigr\},\qquad 1\le h\le\lfloor q/2\rfloor .
\]
For $h<q/2$ the graph $C_h$ is $2$-regular; if $q$ is even, $C_{q/2}$ is a
perfect matching. Hence every $\rho$-invariant graph is regular: if it contains
$i$ of the $2$-regular orbits, its degree is $2i$, or $2i+1$ if it also
contains~$C_{q/2}$. For an integer $u$ let
\[
  A_q(u)=\sum_G(-1)^{o_\rho(G)},
\]
the sum over the $\rho$-invariant graphs $G$ on $\Z_q$ that are regular of
degree less than~$u$.

\begin{lemma}\label{lem:one}
Let $q\ge2$ and $r=\lfloor q/2\rfloor$. Then $A_q(u)=0$ if $u\le0$, or if $q$
and $u$ are both even. Otherwise
\[
  A_q(u)=(-1)^j\binom{r-1}{j},\qquad j=\lfloor (u-1)/2\rfloor .
\]
In particular $A_q(u)\ne0$ for $1\le u\le q-1$, unless $q$ and $u$ are both
even.
\end{lemma}

\begin{proof}
For $u\le0$ the sum is empty; let $u\ge1$. If $q=2r+1$, there are $r\ge1$
orbits, all $2$-regular, and
$A_q(u)=\sum_{i=0}^{j}(-1)^i\binom ri=(-1)^j\binom{r-1}{j}$, by induction on
$j$ with Pascal's rule. If $q=2r$, there are $r-1$ orbits that are $2$-regular
and the matching~$C_r$. Adding or removing $C_r$ changes the sign of a graph
and changes its degree between $2i$ and $2i+1$. So the graphs with $2i+1<u$
cancel in pairs, and there remain the graphs of degree $2i$ without $C_r$ for
which $2i<u\le 2i+1$. There are none if $u$ is even, and if $u=2j+1$ there are
$\binom{r-1}{j}$ of them, each of sign $(-1)^j$. Finally, if
$1\le u\le q-1$ and $q$, $u$ are not both even, then $0\le j\le r-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sums}(a)]
Identify $[n]$ with $\Z_n$ so that $\sigma=\rho$. A $\sigma$-invariant graph is
regular, of degree $c$ say; its number of vertices of degree at least $d$ is
$n$ if $c\ge d$ and $0$ otherwise. As $1\le k\le n$, the graph lies in
$\Delta_{n,k,d}$ if and only if $c<d$. Hence $S_{n,k,d}(\sigma)=A_n(d)$, and
Lemma~\ref{lem:one} applies.
\end{proof}

\section{Two cycles}\label{sec:two}

Let $n=2m$ with $m\ge2$. Take $\Z_m\times\{0,1\}$ as the vertex set and let
$\sigma(a,i)=(a+1,i)$, a product of two disjoint $m$-cycles. Call
$\Z_m\times\{i\}$ side~$i$. The pairs inside side $i$ form the orbits
$C_h^{(i)}$, $1\le h\le\lfloor m/2\rfloor$, copies of the orbits of
Section~\ref{sec:one} with $q=m$. The pairs that join the two sides form $m$
orbits
\[
  M_b=\bigl\{\{(a,0),(a+b,1)\}: a\in\Z_m\bigr\},\qquad b\in\Z_m ,
\]
each of them a perfect matching (Figure~\ref{fig:orbits}). In all, $\sigma$ has
$2\lfloor m/2\rfloor+m$ orbits on~$E$. So a $\sigma$-invariant graph $G$
consists of $\rho$-invariant graphs $G_0$ and $G_1$ on the two sides, regular
of degrees $c_0$ and $c_1$ say, together with $t$ of the matchings $M_b$; then
\begin{equation}\label{eq:sides}
  \text{every vertex of side $i$ has degree $c_i+t$,\qquad and\qquad}
  o_\sigma(G)=o_\rho(G_0)+o_\rho(G_1)+t .
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  vtx/.style={circle,fill=black,inner sep=0pt,minimum size=3.6pt},
  grey/.style={draw=black!38,line width=0.9pt},
  dark/.style={draw=black,line width=1.3pt}]
 \begin{scope}
  \foreach \i in {0,...,9} { \draw[grey] (90-36*\i:1.35) -- (54-36*\i:1.35); }
  \foreach \i in {0,...,4} { \draw[dark] (90-36*\i:1.35) -- (270-36*\i:1.35); }
  \foreach \i in {0,...,9} { \node[vtx] at (90-36*\i:1.35) {}; }
  \node[font=\small] at (0,-1.85) {(a)\ \ one $10$-cycle};
 \end{scope}
 \begin{scope}[shift={(4.7,0)}]
  \foreach \i in {0,...,4} { \draw[grey] (90-72*\i:1.35) -- (18-72*\i:1.35); }
  \foreach \i in {0,...,4} { \draw[grey] (90-72*\i:0.62) -- (-54-72*\i:0.62); }
  \foreach \i in {0,...,4} { \draw[dark] (90-72*\i:1.35) -- (90-72*\i:0.62); }
  \foreach \i in {0,...,4} { \node[vtx] at (90-72*\i:1.35) {}; \node[vtx] at (90-72*\i:0.62) {}; }
  \node[font=\small] at (0,-1.85) {(b)\ \ two $5$-cycles: $M_0$};
 \end{scope}
 \begin{scope}[shift={(9.4,0)}]
  \foreach \i in {0,...,4} { \draw[grey] (90-72*\i:1.35) -- (18-72*\i:1.35); }
  \foreach \i in {0,...,4} { \draw[grey] (90-72*\i:0.62) -- (-54-72*\i:0.62); }
  \foreach \i in {0,...,4} { \draw[dark] (90-72*\i:1.35) -- (18-72*\i:0.62); }
  \foreach \i in {0,...,4} { \node[vtx] at (90-72*\i:1.35) {}; \node[vtx] at (90-72*\i:0.62) {}; }
  \node[font=\small] at (0,-1.85) {(c)\ \ two $5$-cycles: $M_1$};
 \end{scope}
\end{tikzpicture}
\caption{Edge orbits for $n=10$. (a) Under a $10$-cycle: the $2$-regular orbit
$C_1$ (grey) and the antipodal matching $C_5$ (black). (b), (c) Under two
$5$-cycles, which rotate the outer and the inner vertices: the orbits
$C_1^{(0)}$ and $C_2^{(1)}$ inside the two sides (grey) and a cross orbit
(black), $M_0$ in (b) and $M_1$ in (c). Adding a cross orbit that is not yet
present to an invariant graph raises every degree by one.}
\label{fig:orbits}
\end{figure}

\begin{proposition}\label{prop:two}
Let $n=2m\ge4$ and let $\sigma$ be as above. For $1\le k\le n$ and
$1\le d\le n-1$,
\[
  S_{n,k,d}(\sigma)=\begin{cases} Q_m(d) & \text{if } k\le m,\\
  -Q_m(d) & \text{if } k>m,\end{cases}
  \qquad\text{where}\qquad
  Q_m(d)=\sum_{t=0}^{m}(-1)^t\binom mt A_m(d-t)^2 .
\]
\end{proposition}

\begin{proof}
By~\eqref{eq:sides}, the number of vertices of $G$ of degree at least $d$ is
$m$ times the number of sides $i$ with $c_i+t\ge d$. Fix a set of $t$
matchings. If $k\le m$, then $G\in\Delta_{n,k,d}$ if and only if $c_0<d-t$ and
$c_1<d-t$, and the signed number of such $G$ is $(-1)^tA_m(d-t)^2$. If $k>m$,
then $G\in\Delta_{n,k,d}$ if and only if $c_0<d-t$ or $c_1<d-t$. By
inclusion--exclusion the signed number of such $G$ is
$(-1)^t\bigl(2A_m(d-t)\cdot0-A_m(d-t)^2\bigr)$, where $0$ is the signed number
of all $\rho$-invariant graphs on one side; it vanishes because $\rho$ has at
least one orbit. Summing over the $\binom mt$ sets of $t$ matchings gives the
claim.
\end{proof}

\begin{proposition}\label{prop:neg}
Let $m\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $Q_m(2m-d)=(-1)^m\,Q_m(d)$ for $1\le d\le 2m-1$.
\item If $d$ is even and $2\le d\le m$, then $Q_m(d)<0$.
\end{enumerate}
Consequently $Q_m(d)\ne0$ for every even $d$ with $2\le d\le 2m-2$. It is
negative, except that it is positive when $m$ is odd and $d>m$.
\end{proposition}

\begin{proof}
(i) By~\eqref{eq:dual} the dual of $P_{n,1,d}$ is $P_{n,n,n-d}$, and $\sigma$
has $2\lfloor m/2\rfloor+m$ orbits on~$E$, a number of the parity of~$m$. So
Lemma~\ref{lem:dual} gives $S_{n,n,n-d}(\sigma)=(-1)^{m+1}S_{n,1,d}(\sigma)$,
which by Proposition~\ref{prop:two} reads $-Q_m(2m-d)=(-1)^{m+1}Q_m(d)$.

(ii) Suppose first that $m$ is even. By Lemma~\ref{lem:one}, $A_m(d-t)=0$ for
even $t$, so $Q_m(d)=-\sum_{t\text{ odd}}\binom mt A_m(d-t)^2\le0$. The term
$t=1$ is negative, because $d-1$ is odd and $1\le d-1\le m-1$.

Now let $m=2r+1$ and $d=2s$, so that $r\ge1$ and $1\le s\le r$. By
Lemma~\ref{lem:one},
\[
  A_m(d-2i)^2=A_m(d-2i-1)^2=B_i:=\binom{r-1}{s-1-i}^{2}\qquad(i\ge0),
\]
both sides being $0$ for $i\ge s$. Pairing the terms $t=2i$ and $t=2i+1$ gives
\[
  Q_m(d)=\sum_{i=0}^{r}D_iB_i,\qquad D_i=\binom m{2i}-\binom m{2i+1} .
\]
By the symmetry of the binomial coefficients, $D_{r-i}=-D_i$; in particular
$D_{r/2}=0$ when $r$ is even. Hence
\[
  Q_m(d)=\sum_{0\le i<r/2}D_i\,(B_i-B_{r-i}) .
\]
For $i<r/2$ we have $2i+1\le r<m/2$, so $\binom m{2i}<\binom m{2i+1}$ and
$D_i<0$. We claim that $B_i\ge B_{r-i}$ for these~$i$. Put $x=s-1-i$ and
$y=s-1-(r-i)$. Then $y<x$ and $x+y=2s-2-r\le r-2$. If $y<0$ then $B_{r-i}=0$.
Otherwise $0\le y<x\le r-1-y$, and $\binom{r-1}{x}\ge\binom{r-1}{y}$ because
the binomial coefficients $\binom{r-1}{\cdot}$ are symmetric and unimodal. So
no term of the last sum is positive. The term $i=0$ is negative, since
$D_0=1-m<0$, $B_0=\binom{r-1}{s-1}^2>0$ and $B_r=0$.

For the last statement let $d$ be even with $m<d\le 2m-2$. Then $2m-d$ is even
and $2\le 2m-d<m$, so $Q_m(d)=(-1)^mQ_m(2m-d)$ by~(i), and $Q_m(2m-d)<0$
by~(ii).
\end{proof}

\begin{example}\label{ex:ten}
Let $(n,k,d)=(10,5,4)$. A $10$-cycle gives $S=A_{10}(4)=0$. For two $5$-cycles,
$(A_5(4),A_5(3),A_5(2),A_5(1),A_5(0))=(-1,-1,1,1,0)$, and
$S=Q_5(4)=1-5+10-10+0=-4$. For $(n,k,d)=(12,5,4)$ a $12$-cycle again gives
$0$. For two $6$-cycles only odd $t$ contribute; $A_6(3)=-2$ and $A_6(1)=1$,
so $S=Q_6(4)=-6\cdot4-20\cdot1=-44$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:sums}(b)]
Here $m\ge2$ and $2\le d\le n-2$, because $n$ and $d$ are even and
$1\le d\le n-1$. By Proposition~\ref{prop:two}, $S_{n,k,d}(\sigma)=\pm Q_m(d)$,
and $Q_m(d)\ne0$ by Proposition~\ref{prop:neg}.
\end{proof}

\section{Conclusion of the proofs, and remarks}\label{sec:remarks}

\begin{proof}[Proof of Theorem~\ref{thm:main} and of
Corollaries~\ref{cor:acyclic} and~\ref{cor:count}]
By Theorem~\ref{thm:sums} there is a permutation $\sigma$ of $[n]$ with
$S_{n,k,d}(\sigma)\ne0$: an $n$-cycle if $n$ or $d$ is odd, and a product of two
$n/2$-cycles otherwise. It preserves $\Delta_{n,k,d}$. A decision tree for
$P_{n,k,d}$ is a decision tree for $\Delta_{n,k,d}$ with the two outputs
exchanged, so by Proposition~\ref{prop:test} its depth is at least
$|E|=\binom n2$. Corollary~\ref{cor:acyclic} is the first inequality of
Proposition~\ref{prop:quant}, and the two inequalities together give the
statement of Corollary~\ref{cor:count} about the graphs not in $P_{n,k,d}$.
For the graphs
in $P_{n,k,d}$, pass to the dual. Write $\Delta=\Delta_{n,k,d}$. The tree
$\cT$ gives a decision tree for $\Delta^*$ that queries every pair on
$E\setminus G$ if and only if $\cT$ does on~$G$, and $E\setminus G\in\Delta^*$
if and only if $G\in P_{n,k,d}$. By Proposition~\ref{prop:quant} and
Lemma~\ref{lem:dual} the number of such graphs is at least
$|S_{\Delta^*}(\sigma)|=|S_{n,k,d}(\sigma)|$.
\end{proof}

The proof of Theorem~\ref{thm:sums}(a) uses only the values of the property on
regular graphs. This gives the following.

\begin{proposition}[Properties of the degree sequence]\label{prop:degseq}
Let $P$ be a nontrivial monotone graph property on $n$ vertices that depends
only on the degree sequence of the graph, and let $c$ be the least degree of a
regular graph in~$P$. Then $S_{2^E\setminus P}(\sigma)=A_n(c)$ for an $n$-cycle
$\sigma$. Consequently $P$ is evasive if $n$ is odd or $c$ is odd.
\end{proposition}

\begin{proof}
The empty graph is not in $P$ and the complete graph is, so $1\le c\le n-1$.
Regular graphs of the same degree have the same degree sequence, so every
regular graph of degree $c$ is in~$P$. Regular graphs of degrees $c\le c'$ can
be chosen nested: take unions of the classes of a $1$-factorization of $K_n$ if
$n$ is even, and of the orbits $C_h$ if $n$ is odd, when all regular graphs
have even degree. Since $P$ is monotone, a regular graph belongs to $P$ if and
only if its degree is at least~$c$. As in the proof of
Theorem~\ref{thm:sums}(a), $S_{2^E\setminus P}(\sigma)=A_n(c)$, which is not
zero unless $n$ and $c$ are both even, by Lemma~\ref{lem:one}. Then
Proposition~\ref{prop:test} applies.
\end{proof}

When $n$ and $c$ are both even, the computation of Section~\ref{sec:two} does
not carry over, because the value of the property on a graph with one degree
on each half of the vertices is not determined by~$c$. We do not know whether
every nontrivial monotone property of the degree sequence is evasive.

For $\sigma=\id$ the sum~\eqref{eq:S} is
$S_{n,k,d}(\id)=\sum_{G\in\Delta_{n,k,d}}(-1)^{|G|}$, the negative of the
reduced Euler characteristic of $\Delta_{n,k,d}$. That a property is evasive
when this sum is not zero is the oldest test of
all~\cite[Theorem~4 and Corollary~1]{BvEBL}; it is the case $\sigma=\id$ of
Proposition~\ref{prop:test}. The sum reduces to the case $k=1$ and a count of
regular graphs.

\begin{proposition}[Euler characteristic]\label{prop:euler}
Let $B_{n,d}=S_{n,1,d}(\id)$ be the sum of $(-1)^{|G|}$ over the graphs $G$ on
$n$ vertices of maximum degree at most $d-1$, and let $R_{n,d}$ be the sum of
$(-1)^{|G|}$ over the $(d-1)$-regular graphs $G$ on $n-1$ vertices. Then, for
$1\le k\le n$ and $1\le d\le n-1$,
\[
  S_{n,k,d}(\id)=(-1)^{k-1}\Bigl(\tbinom{n-1}{k-1}\,B_{n,d}
  -n\tbinom{n-2}{k-2}\,R_{n,d}\Bigr) .
\]
\end{proposition}

\begin{proof}
Call a vertex low if its degree is at most $d-1$. Then $\Delta_{n,k,d}$
consists of the graphs with at least $L=n-k+1$ low vertices. For a set $J$ of
vertices let $T(J)$ be the sum of $(-1)^{|G|}$ over the graphs $G$ in which
every vertex of $J$ is low. For $\ell\ge0$ the sum
$\sum_{j\ge L}(-1)^{j-L}\binom{j-1}{L-1}\binom{\ell}{j}$ is $1$ if $\ell\ge L$
and $0$ otherwise; applying this to the number $\ell$ of low vertices of each
graph gives
\[
  S_{n,k,d}(\id)=\sum_{j\ge L}(-1)^{j-L}\tbinom{j-1}{L-1}\sum_{|J|=j}T(J) .
\]
If two vertices lie outside $J$, adding or removing the edge between them
changes the sign of a graph and nothing else, so $T(J)=0$. If $J=[n]$ then
$T(J)=B_{n,d}$. Let $J=[n]\setminus\{w\}$. Fix the edges inside $J$, with all
degrees at most $d-1$; the vertex $w$ may then be joined to any set of
vertices of $J$ whose degree so far is at most $d-2$, and the signed number of
such sets is $0$ unless there is no such vertex. So only the $(d-1)$-regular
graphs on $J$ contribute, with $w$ isolated, and $T(J)=R_{n,d}$. The terms
$j=n$ and, for $k\ge2$, $j=n-1$ give the formula.
\end{proof}

\begin{remark}[Values of the Euler characteristic]\label{rem:euler}
If $(n-1)(d-1)$ is odd, there is no $(d-1)$-regular graph on $n-1$ vertices
and $R_{n,d}=0$. Otherwise $R_{n,d}$ is $(-1)^{(n-1)(d-1)/2}$ times the number
of $(d-1)$-regular graphs on $n-1$ labelled vertices. For $(n,k,d)=(10,5,4)$
the product is odd, $B_{10,4}=-4{,}927{,}104$, and
$S_{10,5,4}(\id)=\binom94B_{10,4}=-620{,}815{,}104$. By
Corollary~\ref{cor:count}, every decision tree for $P_{10,5,4}$ therefore
queries all $45$ pairs on at least $620{,}815{,}104$ graphs with the property
and on as many graphs without it, among the $2^{45}\approx3.5\cdot10^{13}$
graphs on $10$ vertices. Likewise $S_{12,5,4}(\id)=1{,}573{,}065{,}885{,}600$.

A computation with Proposition~\ref{prop:euler} shows that
$S_{n,k,d}(\id)\ne0$ for all $1\le k\le n$ and $1\le d<n\le 17$; here $B_{n,d}$
and the numbers of regular graphs were computed by removing one vertex at a
time and recording the degrees still allowed at the others. So for $n\le17$
Theorem~\ref{thm:main} also follows from the test of~\cite{BvEBL} alone. For
$n\le7$ the values agree with the generating functions
of~\cite[Proposition~11.23, Theorems~12.22 and~12.23]{JonT} for
$(k,d)=(1,2)$, $(1,3)$ and $(n,2)$, and $|S_{n,1,n-1}(\id)|=n-1$ for
$3\le n\le17$, in accordance with~\cite{Singh}. For every odd prime $n$,
nonvanishing follows from Theorem~\ref{thm:sums}(a): if $\sigma$ is an
$n$-cycle, the graphs in
$\Delta_{n,k,d}$ that are not fixed by $\sigma$ fall into orbits of size $n$,
and $(-1)^{|G|}=(-1)^{o_\sigma(G)}$ for the fixed ones, so
$S_{n,k,d}(\id)\equiv S_{n,k,d}(\sigma)\pmod n$, and a binomial coefficient
$\binom ab$ with $0\le b\le a<n$ is not divisible by~$n$. We do not know
whether $S_{n,k,d}(\id)\ne0$ for all~$n$.
\end{remark}

\begin{remark}[Certificates]\label{rem:cert}
The lower bound of Theorem~\ref{thm:main} concerns deterministic queries. A
positive answer has a short proof: if $G\in P_{n,k,d}$, choose $k$ vertices of
degree at least $d$ and $d$ edges at each of them. These at most $kd$ edges
form a graph in $P_{n,k,d}$, and so does every graph that contains them. For
$d\ge2$ and $n\ge k(d+1)$ the bound $kd$ cannot be improved: in the union of
$k$ disjoint stars $K_{1,d}$ and $n-k(d+1)$ isolated vertices, deleting any
edge leaves only $k-1$ vertices of degree at least~$d$. For $(k,d)=(5,4)$, a
graph with the property has a set of at most $20$ edges that proves it, and
$20$ can be necessary when $n\ge25$, whereas deciding the property takes
$\binom n2$ queries. Both statements are in the Lean file of
Section~\ref{sec:lean}.
\end{remark}

\begin{remark}[The simple strategy]\label{rem:strategy}
An elementary way to prove evasiveness is the adversary of Milner and
Welsh~\cite{MW}, which according to~\cite[Section~3.2]{BMZ} is presented
in~\cite[p.~406]{BolB}: answer a query $e$ by ``present'' if $e$ together with
the edges already declared present forms a graph in $\Delta$, and by ``absent''
otherwise. This adversary forces all queries if and only if for all
$W\in\Delta$ and $e\in W$ there is $f\notin W$ with
$(W\setminus\{e\})\cup\{f\}\in\Delta$~\cite[Section~3, Exercise~5]{BMZ}. For
degree thresholds the condition holds in some cases, trivially for
$(k,d)=(1,1)$ and $(n,n-1)$, but not in general. A smallest example is
$(n,k,d)=(4,1,2)$, where $\Delta$ consists of the matchings: let
$W=\{12,34\}$ and $e=12$. Adding any other pair to $\{34\}$ creates a vertex of
degree~$2$, so an algorithm that queries $34$ and then $13$, $14$, $23$ and
$24$ knows that the maximum degree is at most $1$ without querying~$12$. The
condition also fails for the case $(10,5,4)$. Let $W$ consist of a $K_4$ on
$v_1,\dots,v_4$, a $6$-cycle $w_1w_2\cdots w_6$, and the edges $w_1v_1$,
$w_2v_1$, $w_3v_2$, $w_4v_2$, $w_5v_3$, $w_6v_4$. In $W\setminus\{v_1v_2\}$
every $v_i$ has degree $4$ and every $w_i$ has degree~$3$, and each edge
outside $W$ raises some $w_i$ to degree~$4$. An algorithm that first queries
the $17$ edges of $W\setminus\{v_1v_2\}$, all declared present, and then the
$27$ edges outside $W$, all declared absent, knows without querying $v_1v_2$
that the graph has only four vertices of degree at least~$4$.
\end{remark}

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} has been formalized in Lean~4~\cite{Lean4} with the
library mathlib~\cite{mathlib}. The development is a single file,
\lean{DegreeThresholds.lean}, of 2{,}802 lines with 174 theorems, 86 of them
public and 88 private. It imports only mathlib; in particular
Proposition~\ref{prop:test} is proved there from first principles. Decision
trees, evasiveness and the property are defined as follows (excerpts; variable
declarations and documentation comments are omitted).\par\smallskip
{\small\noindent\begin{minipage}{\textwidth}
\begin{verbatim}
inductive Tree (E : Type)
  | leaf (value : Bool)
  | query (edge : E) (no yes : Tree E)

def Tree.depth : Tree E → ℕ
  | .leaf _ => 0
  | .query _ no yes => max no.depth yes.depth + 1

def Tree.eval [DecidableEq E] (t : Tree E) (S : Finset E) : Bool :=
  match t with
  | .leaf b => b
  | .query e no yes => if e ∈ S then yes.eval S else no.eval S

def Evasive [DecidableEq E] [Fintype E] (f : Finset E → Bool) : Prop :=
  ∀ t : Tree E, (∀ S, t.eval S = f S) → Fintype.card E ≤ t.depth

abbrev GraphEdge (n : ℕ) := {e : Finset (Fin n) // e.card = 2}

def degree (G : Finset (GraphEdge n)) (v : Fin n) : ℕ :=
  (G.filter fun e => v ∈ e.val).card

def atLeastDegree (k r : ℕ) (G : Finset (GraphEdge n)) : Bool :=
  decide (k ≤ (univ.filter fun x => r ≤ degree G x).card)
\end{verbatim}
\end{minipage}\par}
\smallskip
\noindent The main statement is\par\nopagebreak
{\small
\begin{verbatim}
theorem degree_threshold_evasive {n k d : ℕ} (hk : 1 ≤ k) (hkn : k ≤ n)
    (hd : 1 ≤ d) (hdn : d < n) :
    Evasive (atLeastDegree (n := n) k d)
\end{verbatim}
}
\noindent Thus a graph on $n$ vertices is a finite set of $2$-element subsets
of \lean{Fin n}; in \lean{atLeastDegree} the threshold $d$ is called~\lean{r};
and \lean{Evasive f} says that every tree computing $f$ has depth at least the
number of pairs, which is $\binom n2$ (\lean{graphEdge\_card}). A tree in Lean
may query the same pair more than once on a branch, and \lean{Tree.depth} is
the height of the tree. For trees that do not repeat queries this is the depth
of Section~\ref{sec:intro}, and removing repeated queries does not increase
the height; so \lean{Evasive} is evasiveness as defined there. The theorem
\lean{Evasive.must\_query\_all} carries out this reduction: for every tree
that computes an evasive~$f$, with or without repeated queries, there is an
input on which every element is queried. Its instance
\lean{degree\_threshold\_all\_queries} says that for every tree that computes
$P_{n,k,d}$ there is an input on which it queries $\binom n2$ distinct pairs.
The matching upper bound is \lean{exists\_full\_tree}. These few definitions
and statements are all that has to be read in order to see that the formal
statement is Theorem~\ref{thm:main}. Table~\ref{tab:lean} relates the steps of
this paper to the Lean declarations.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}%
  >{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
In this paper & Related Lean declarations \\
\midrule
Proposition~\ref{prop:test} (cyclic test) &
  \lean{fixedSum\_zero}; Step~1: \lean{Tree.matched\_no}; Step~2:
  \lean{Matched.contracts}; Step~3: \lean{Contracts.trace\_zero}, with the
  signs from \lean{orientation\_cycles} \\
Lemma~\ref{lem:one} &
  \lean{signedSum\_cyclic}, \lean{signedSum\_cyclic\_even} \\
Theorem~\ref{thm:sums}(a) and its use &
  \lean{cyclic\_orbit\_test}, \lean{OrbitTest.vanish},
  \lean{degree\_one\_cycle} \\
Proposition~\ref{prop:two} and its use &
  \lean{two\_cycles\_chart}, \lean{AllRanks.orbit\_total} (private),
  \lean{degree\_two\_cycles} \\
Proposition~\ref{prop:neg}, nonvanishing &
  \lean{evenSum\_ne}, \lean{twoCycleSum\_odd}, \lean{gap\_sum\_neg}
  (private), \lean{gap\_sum\_ne}, \lean{twoCycleSum\_ne} \\
Theorem~\ref{thm:main} &
  \lean{degree\_threshold\_evasive}, \lean{degree\_threshold\_all\_queries} \\
Remark~\ref{rem:cert} (certificates) &
  \lean{atLeastDegree\_certificate}, \lean{degree\_threshold\_sharp} \\
\bottomrule
\end{tabular}
\caption{Correspondence between this paper and the Lean development.}
\label{tab:lean}
\end{table}

\paragraph{Differences from the proof above.}
The formal proof differs from the one given here in two places. In Step~2 of
Proposition~\ref{prop:test}, instead of counting a rank over~$\Q$, it
constructs by induction along an ordered pairing an integral contraction $H$
with $\bd H+H\bd=\id$ (\lean{Matched.contracts}), and in Step~3 it deduces
$\tr\tau=0$ from~$H$ (\lean{Contracts.trace\_zero}). And it proves
$Q_m(d)\ne0$ for all even $d$
with $2\le d\le 2m-2$ directly: for odd $m$ the inequality of
Proposition~\ref{prop:neg}(ii) is \lean{gap\_sum\_neg}, and the case $d>m$ is
reduced to it by reversing the order of summation (\lean{gap\_sum\_ne}), not
by duality. Not formalized are Proposition~\ref{prop:quant},
Lemma~\ref{lem:dual}, Proposition~\ref{prop:neg}(i),
Corollaries~\ref{cor:acyclic} and~\ref{cor:count} (the development does not
define the homology of~$\Delta_{n,k,d}$), Proposition~\ref{prop:euler} and
Remarks~\ref{rem:euler} and~\ref{rem:strategy}. Of
Proposition~\ref{prop:degseq} the file contains the main step, in two parts.
\lean{cyclic\_orbit\_test} gives the orbit test for every monotone function
that depends only on the multiset of degrees. \lean{OrbitTest.vanish} derives
the vanishing of the signed sum from such a test together with a cutoff on
regular graphs, which it takes as a hypothesis. That such a cutoff exists is
proved only in the paper.

\paragraph{What was checked.}
The file was compiled with Lean~4.19.0 and mathlib at tag \lean{v4.19.0}. For
this paper it was rebuilt from source, together with the part of mathlib that
it uses; the build completed without errors or warnings. A script,
\lean{Audit.lean}, collects the axioms on which the theorem declarations of the
module depend, all $414$ of them including automatically generated ones, and
reports only \lean{propext}, \lean{Quot.sound} and \lean{Classical.choice}, the
three standard axioms of Lean's classical logic. The source contains no
\lean{sorry}, no added axiom, no \lean{native\_decide}, no \lean{unsafe} code
and no user-defined notation or macros. The two Lean files, with the files
that pin the toolchain and mathlib, \LeanSource. Their SHA-256 digests
are\par\nopagebreak
{\footnotesize
\begin{verbatim}
d25c6ea191aa4c9b2268aaf936be6a889f0dc43ac54d7af07753ea8f0896194c  DegreeThresholds.lean
9ad44600d47be9615b4c2854b7ce461a44445e4bfdf2d2df1d2bb9b4c436ebcb  Audit.lean
\end{verbatim}
}

\paragraph{Other checks.}
Independently of Lean, the formulas of Theorem~\ref{thm:sums},
Propositions~\ref{prop:two} and~\ref{prop:neg} and Lemma~\ref{lem:dual} were
compared with an enumeration of all invariant graphs for every $(n,k,d)$ with
$n\le20$ ($2{,}660$ triples), and with the definition~\eqref{eq:S} evaluated
over all graphs for $n\le7$. The decision-tree complexity of $P_{n,k,d}$ was
computed exactly, by exhaustive minimax over partial inputs, for the $70$
properties with $n\le6$; each has complexity $\binom n2$.
Proposition~\ref{prop:euler} was compared with a sum over all graphs for
$n\le7$, and the values of $S_{n,k,d}(\id)$ for $n\le17$ were computed by two
programs written separately, one of which uses the proposition.
Proposition~\ref{prop:test} and both inequalities of
Proposition~\ref{prop:quant} were tested on all $7{,}778$ families closed under
taking subsets on ground sets of one to five elements, with every permutation
that preserves the family. For each family the dimension of $\ker\bd/\im\bd$
was computed from the rank of $\bd$ over~$\Q$, and the least number of members,
and of non-members, on which a decision tree queries every element was found by
exhaustive search over partial inputs. For the $62$ degree thresholds with
$4\le n\le6$ the same two least numbers were computed and compared with
$|S_{n,k,d}(\sigma)|$ for a permutation $\sigma$ of every cycle type; this
tests Corollary~\ref{cor:count}, not the statement on homology. The examples
of Remark~\ref{rem:strategy} and of the paragraph on the method in
Section~\ref{sec:intro} were checked by program as well. The reviews described
in the AI statement repeated overlapping parts of these computations with
programs of their own.

\section*{AI statement}
\addcontentsline{toc}{section}{AI statement}

The mathematics of this paper and its formalization were generated by AI
systems, and the text was written by an AI system. To the best of our
knowledge the contributions were as follows.

\emph{ChatGPT} (OpenAI, GPT-6.3 Astra, Ultra), prompted by the first author,
produced the result: Theorem~\ref{thm:main} and its proof, namely the cyclic
test with the linear-algebra proof of Section~\ref{sec:test}, the counts of
Sections~\ref{sec:one} and~\ref{sec:two} and the inequality of
Proposition~\ref{prop:neg}(ii); the statements on certificates in
Remark~\ref{rem:cert}; a three-page note presenting the proof; and the Lean
formalization of Section~\ref{sec:lean} with its audit script.

\emph{Claude} (Anthropic; model Claude Fable~5.2), prompted by the second
author, was given that note and the Lean files, and nothing else from the
ChatGPT sessions. It reviewed the mathematical argument of the note. It
rebuilt the Lean development from source, ran the audit, and compared the
formal statement with the informal one. It wrote and ran programs for the
numerical checks reported in Sections~\ref{sec:remarks} and~\ref{sec:lean}. It
searched the literature: the comparison with earlier work in
Section~\ref{sec:intro} is its work, the note having cited only~\cite{KSS},
\cite{BvEBL} and~\cite{BBKN}. And it wrote the first version of this paper. In
doing so it kept the structure of ChatGPT's proof and made these changes and
additions: Lemma~\ref{lem:dual}, which replaces an appeal to complementing the
inputs of a decision tree; a shorter argument for the triangular matrix in
Step~2 of Proposition~\ref{prop:test}; the formulation of
Theorem~\ref{thm:sums}; the statement that $\Delta_{n,k,d}$ is not
$\Q$-acyclic; and the remarks on properties of the degree sequence, on the
Euler characteristic and on the simple strategy, which are now
Proposition~\ref{prop:degseq} and parts of Remarks~\ref{rem:euler}
and~\ref{rem:strategy}.

\emph{Three reviews and a revision.} The first version was reviewed three
times in the manner of a referee: by Claude, in the session that had written
it; by a second instance of Claude, the same model, which was given only the
paper and the Lean files; and by a separate session of ChatGPT (GPT-6.3 Astra,
Extra High), which was given the paper, the note and the Lean files. Each
review found the proofs correct. Each repeated part of the numerical checks
with programs of its own and checked references, with different coverage:
only the two Claude reviews ran Lean again and checked every reference against
a registry. Claude, prompted by the second author, then revised the paper in
the light of the three reports and checked at the sources the points on which
they disagreed. The main changes of the
revision, and the reports that prompted them, are these. All three reports
asked for the conventions on decision trees to be made explicit. In the
account of earlier work, the theorem of Shparlinski~\cite{Shp} and Triesch's
dissertation~\cite{TriDiss} come from the first Claude report and the ChatGPT
report; the duals of the examples of~\cite{BvEBL} from the second Claude
report and the ChatGPT report; and the cases with small $k$ and $d$ that
follow from Triesch's results on planar, bipartite and large-girth properties
from the ChatGPT report. The ChatGPT report also proposed
Proposition~\ref{prop:quant} with Corollary~\ref{cor:count},
Proposition~\ref{prop:neg}(i), Proposition~\ref{prop:euler} and the second
example in Example~\ref{ex:ten}, and asked for Remark~\ref{rem:cert} to be
restored from the note. The second Claude report corrected the count of
theorems in the Lean file, found that Hexagon accepts Lean files, and supplied
the four-vertex example of Remark~\ref{rem:strategy}. In revising, Claude also
added the use of~\cite[Theorem~1.4(d)]{BBKN}, the paragraph on the method in
Section~\ref{sec:intro}, the extension of the computations of
Remark~\ref{rem:euler} to $n\le17$, and the checks of the new statements that
are reported in Section~\ref{sec:lean}. The statements added in the revision
are not formalized.

\emph{A second report and a second revision.} ChatGPT, as reviewer, then
examined the revised paper and wrote a second report. It checked the proofs of
the statements added in the revision and found no gap, and it recomputed with
programs of its own the values given by Proposition~\ref{prop:euler} for
$n\le17$ and the tests of Proposition~\ref{prop:quant} and
Corollary~\ref{cor:count}. Claude checked each point of that report at the
sources or by computation and revised the paper once more. From the report
come the example of triangle containment and the argument on solvable groups
in the paragraph on the method; the precise account, in
Section~\ref{sec:lean}, of what the computations test and of how the steps of
Proposition~\ref{prop:test} correspond to the Lean file; and a number of
corrections of wording. The reference to~\cite[Theorem~5.3]{CKS}, which the
second Claude report had proposed and this report proposed again, was added
once Claude had checked the statement of that theorem in a copy of the paper;
before, it had seen only the abstract.

The first author initiated and directed the work with ChatGPT. The second
author directed the checking and the writing. The authors do not fully
understand the paper contents, especially the proofs. The authors repeatedly prompted
for accurate checks for citations, but have not personally checked
the prior work and the citations to the literature. The references were
checked against registries, and against the sources where these could be
opened, by Claude in its two reviews and, for the entries added later, in the
first revision; the sources that could not be read are listed in
Section~\ref{sec:intro}. This AI
statement was drafted by Claude and edited by the authors.

Tools: Lean~4.19.0 with mathlib \lean{v4.19.0}; Python and C programs for the
numerical checks; pdf\LaTeX.

\end{document}